\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.06in,top=1in,bottom=1in,headheight=15pt,headsep=16pt]{geometry}
\usepackage{amsmath,amsthm,newpxtext,newpxmath,microtype,xcolor,fancyhdr,needspace}
\definecolor{ink}{HTML}{153E53}
\definecolor{accent}{HTML}{146A69}
\usepackage[colorlinks=true,urlcolor=accent,linkcolor=ink,citecolor=accent,
  pdfauthor={Serafim Batzoglou},
  pdfkeywords={Strong compactness, cardinal arithmetic, continuum function, fine ultrafilters},
  pdftitle={Ordinal bounds on the continuum above a strongly compact cardinal},
  pdfsubject={Set theory, cardinal arithmetic, fine ultrafilters}]{hyperref}
\newcommand{\PP}{\mathcal P}
\newcommand{\A}{\mathcal A}

\newcommand{\cf}{\operatorname{cf}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\parthead}[1]{\par\smallskip\noindent{\color{ink}\bfseries #1.}\enspace\ignorespaces}
\newcommand{\topic}[2]{\par\addvspace{1.1\baselineskip}%
  \Needspace{4.6\baselineskip}\pdfbookmark[1]{#2}{sec#1}%
  \noindent{\color{ink}\large\bfseries #1.\quad #2}\par\nobreak\smallskip}
\newcommand{\proofurl}{https://github.com/SerafimBatzoglou/strong-compactness-continuum}
\newcommand{\proofrev}{74683fc0d5937f1c61f73c94c7cf2b843504d83e}
\newcommand{\codefile}[2]{\href{\proofurl/blob/\proofrev/#1}{#2}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\title{Ordinal bounds on the continuum above a strongly compact cardinal}
\author{Serafim Batzoglou}
\date{22 December 2026}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Main result}{main}
\begin{center}
{\LARGE\bfseries\color{ink}Ordinal bounds on the continuum\\[4pt]
above a strongly compact cardinal\par}
\medskip
{\large\href{https://orcid.org/0009-0009-1513-8452}{Serafim Batzoglou}\par}
\smallskip
{\small Proof and Lean formalization generated by
\textbf{GPT 6.3 Astra} (OpenAI Codex)\par}
\smallskip
{\small 22 December 2026}
\end{center}
\begin{abstract}
Let $\kappa$ be strongly compact and let $0<\alpha<\kappa$ be an ordinal.
If $2^\nu\leq\nu^{+\alpha}$ for all sufficiently large regular cardinals
$\nu<\kappa$, then $2^\lambda\leq\lambda^{+\alpha}$ for every cardinal
$\lambda\geq\kappa$. The proof counts families of sets by their
restrictions to small domains. At a limit index, we combine families from
several domains using a common enumeration and a single fine ultrafilter.
We formalize this propagation theorem in Lean 4.
Starting from GCH and a supercompact cardinal, we also obtain a model
with a strongly compact $\kappa$ in which $2^\nu<\nu^{+\omega^2}$ at every
infinite cardinal $\nu$, while every smaller fixed bound fails on regular
cardinals unbounded below $\kappa$ and arbitrarily high above it.
\end{abstract}
\noindent
Write $\lambda^{+0}=\lambda$,
$\lambda^{+(\beta+1)}=(\lambda^{+\beta})^+$ and
$\lambda^{+\eta}=\sup_{\beta<\eta}\lambda^{+\beta}$ for nonzero limits $\eta$.
All arguments take place in ZFC.
\begin{theorem}\label{main}
Let $\kappa$ be strongly compact and $0<\alpha<\kappa$. Suppose that for some
$\rho<\kappa$ we have
\[
  2^\nu\le \nu^{+\alpha}
  \qquad\text{for every infinite regular cardinal }\nu\in[\rho,\kappa).
\]
Then $2^\lambda\le\lambda^{+\alpha}$ for every cardinal $\lambda\ge\kappa$.
\end{theorem}
\noindent
Answering a question of Woodin \cite[Question 5.2]{adu}, Zhixing You
\cite[Theorem A]{you} proved that GCH below a strongly compact cardinal
implies GCH. Theorem~\ref{main} recovers this at $\alpha=1$ and transfers
the bound $2^\nu\le\nu^{++}$ at $\alpha=2$.
At $\alpha=\omega$ we obtain a bound that can vary with the cardinal.
\begin{cor}\label{omega}
Under strong compactness of $\kappa$, if at every sufficiently large regular
$\nu<\kappa$ there is a finite $n$ with $2^\nu\le\nu^{+n}$, the same is true
at every $\lambda\ge\kappa$. The integer may depend on the cardinal.
\end{cor}
\begin{proof}
Use $\alpha=\omega$. By K\"onig's theorem
$\cf(2^\lambda)>\lambda$, whereas $\cf(\lambda^{+\omega})=\omega$.
Thus the conclusion at $\lambda$ is strict, giving a finite bound.
\end{proof}
\parthead{Idea of the proof}
A large power set supplies a large family with few restrictions on each
small set, by grouping branches through the binary tree. We extend the
first-difference argument of You \cite[Lemmas 2.3 and 3.1]{you} to count
such families through successive cardinal bounds. At a limit $\alpha$,
the sizes of the families may approach $\lambda^{+\alpha}$
without any one family reaching it. We put the same index into every
coordinate where it fits. This lets us count the indices by a union and
apply K\"onig's theorem once to the combined family.

\parthead{The limit hypothesis}
For each $\nu$, a strict bound at $\omega^2$ gives some smaller index
that works at $\nu$. Can one choose a single such index on a tail of the
regular cardinals below $\kappa$? Theorem~\ref{separation} gives a
negative answer relative to GCH and a supercompact cardinal.

\parthead{Verification}
Section~7 describes the \href{\proofurl/tree/\proofrev}{Lean formalization}
and the use of Menas's forcing theorem in Theorem~\ref{separation}.

\topic{1}{Counting restrictions with a fine ultrafilter}
\noindent
Fix $|X|=\lambda\ge\kappa$ and a fine $\kappa$-complete ultrafilter $U$
on $I=[X]^{<\kappa}$. Thus $\{x\in I:a\in x\}\in U$ for each $a\in X$.
We use the fine ultrafilter characterization of strong compactness
\cite[Lemma 20.2]{jech}.
Write \emph{almost everywhere} for membership in $U$. A disjunction of
fewer than $\kappa$ alternatives holding almost everywhere has one
alternative holding almost everywhere, by completeness and duality.

For a family $D(x)\subseteq X$ call $D$ fine if each $a\in X$ belongs to
$D(x)$ almost everywhere. Choose a fine $D$ minimizing $d(x)=|D(x)|$
modulo $U$. Indeed, ordinal-valued functions into any fixed ordinal are
well-ordered modulo $U$ by strict inequality almost everywhere. The order
is linear, and countable completeness would realize any descending
$\omega$-sequence at a single point. The candidate $D(x)=x$ shows
$d(x)<\kappa$ almost everywhere. For each cardinal $\theta<\kappa$, fineness and
completeness give $d(x)\ge\theta$ almost everywhere by including a fixed
set of size $\theta$. We may arrange $\aleph_0\le d(x)<\kappa$ everywhere.

For $\A\subseteq\PP(X)$ and tests $T(x)\subseteq\PP(D(x))$ put
\[
 H(T)=\{A\in\A:A\cap D(x)\in T(x)\text{ almost everywhere}\}.
\]
\begin{lemma}\label{count}
Suppose $b\ge\lambda$ and $|H(T)|\le b$ whenever $|T(x)|<d(x)$ almost
everywhere. For every ordinal $\beta<\kappa$,
\[
  |T(x)|\le d(x)^{+\beta}\text{ almost everywhere}
  \quad\Longrightarrow\quad |H(T)|\le b^{+\beta}.
\]
In particular, if $2^{d(x)}\le d(x)^{+\beta}$ almost everywhere, then
$|\A|\le b^{+\beta}$.
\end{lemma}
\begin{proof}
Take tests empty on exceptional indices.
At zero choose injections $q_x:T(x)\to d(x)$ and bijections
$p_x:D(x)\to d(x)$. For each $a\in X$ keep only ranks at most
$p_x(a)$, taking the empty test when $a\notin D(x)$. Each test has size
strictly below $d(x)$. They account for every $A\in H(T)$. In fact, if
$r(x)$ is the rank of $A\cap D(x)$, set to zero where undefined, some
$a$ has $a\in D(x)$ and $p_x(a)\ge r(x)$ almost everywhere. Otherwise
$\{a\in D(x):p_x(a)<r(x)\}$ would give a smaller fine family. Take the union of
the bounds over $a\in X$.

At $\gamma+1$ inject the tests pointwise into $d(x)^{+(\gamma+1)}$.
Order $H(T)$ by the ranks of the restrictions modulo $U$. Distinct
members have distinct ranks modulo $U$ by fineness at a point where
they differ. Cutting the tests strictly below one member's ranks
captures all its predecessors with tests of size at most $d(x)^{+\gamma}$.
Induction bounds each predecessor set by $b^{+\gamma}$, so the order
type is at most $b^{+(\gamma+1)}$.

At a nonzero limit $\eta$ inject into $d(x)^{+\eta}$ and cut below
$d(x)^{+\gamma}$ for each $\gamma<\eta$. Each captured member passes
one of these tests almost everywhere since $|\eta|<\kappa$. The bounds
sum to at most $b^{+\eta}$. Finally take $T(x)=\PP(D(x))$.
\end{proof}

\topic{2}{First differences and regular domains}
\noindent
For $S(x)\subseteq X$ define $u(S)=\{a\in X:a\in S(x)\text{ almost everywhere}\}$.
Minimality gives
\begin{equation}\label{small}
 |S(x)|<d(x)\text{ almost everywhere}\quad\Longrightarrow\quad |u(S)|<\lambda.
\end{equation}
Indeed, otherwise the inverse images of $S(x)$ under a bijection
$X\to u(S)$ would form a smaller fine family.
\begin{lemma}\label{trace}
Let $\A\subseteq\PP(X)$, and suppose that for every $u\in[X]^{<\lambda}$
the family $\tr_u(\A)=\{A\cap u:A\in\A\}$ has size at most $b\ge\lambda$.
If $2^{d(x)}\le d(x)^{+\beta}$ almost everywhere for $\beta<\kappa$,
then $|\A|\le b^{+\beta}$.
\end{lemma}
\begin{proof}
Well-order $X$. For a test of size strictly below $d(x)$ take
$S(x)$ to consist of the least elements of $P\mathbin{\triangle}Q$
for distinct $P,Q\in T(x)$. Counting pairs gives $|S(x)|<d(x)$.
For each distinct $A,B\in H(T)$ their first difference survives in
$D(x)$ almost everywhere, where both restrictions also pass the test.
Thus their first difference lies in $u(S)$. Restriction to $u(S)$ is
injective on $H(T)$, so \eqref{small} gives the hypothesis of
Lemma~\ref{count}.
\end{proof}
For the hypothesis on regular cardinals, we give the ultrafilter
form of Ketonen's calculation of the size of a minimal cover
\cite[Theorem 2.3]{goldberg}. The interval argument also yields the
covering fact of Solovay needed below \cite[Lemmas 20.9--20.11]{jech}.
\begin{lemma}\label{reg}
If $X=\lambda$ is regular, then $d(x)$ is regular almost everywhere
and $|[\lambda]^{<\kappa}|=\lambda$.
\end{lemma}
\begin{proof}
Choose $f:I\to\lambda$ least modulo $U$ above every constant. A strict upper
bound for $D(x)$ supplies a candidate by regularity. Every function
strictly below $f$ modulo $U$ is bounded by a constant modulo $U$.
It follows that $D(x)\cap f(x)$ is cofinal in $f(x)$ almost everywhere.
Otherwise a function choosing a point below $f(x)$ above this intersection
would be bounded by some $a<\lambda$, contrary to fineness at $a$.

For each $z<\lambda$ take $E_z\subseteq z$ cofinal of size $\cf z$.
For each $a<\lambda$ there is $g(a)<\lambda$ such that
$E_{f(x)}$ meets $[a,g(a)]$ almost everywhere. Choose a point at least
$a$ in $E_{f(x)}$ where possible and apply minimality of $f$.
By regularity choose $\lambda$ pairwise disjoint such intervals $J_i$.
Let $M_z=\{i:E_z\cap J_i\ne\varnothing\}$. Then $M_{f(x)}$ is fine and
\[
 d(x)\le |M_{f(x)}|\le\cf f(x)\le d(x)\qquad\text{almost everywhere}.
\]
This proves regularity. Every set in $[\lambda]^{<\kappa}$ is contained
in some $M_z$ of size below $\kappa$ by completeness. Each such $M_z$ has
fewer than $\kappa$ subsets since $\kappa$ is a strong limit. This gives the count.
\end{proof}

\parthead{The strong limit property}
For completeness, use a fine ultrafilter on $[\kappa]^{<\kappa}$ and
pick $a_x\in\kappa\setminus x$. If $\kappa$ injected into $\PP(\tau)$
for $\tau<\kappa$, the image of $a_x$ would be constant almost everywhere.
Indeed, decide membership separately for each element of $\tau$ and
intersect the resulting large sets. Then $a_x$ would be constant almost
everywhere, contradicting fineness.

\topic{3}{Extracting a family at a regular threshold}
\noindent
Assume towards a contradiction that $\lambda\ge\kappa$ is the least
failure of Theorem~\ref{main} at or above $\kappa$. Put $B=\lambda^{+\alpha}$.
A threshold will be a regular cardinal $R$ with $\lambda<R\le B$.
\begin{lemma}\label{extract}
Let $\nu$ be the least cardinal with $2^\nu>R$. Then $\kappa\le\nu\le\lambda$,
$\nu$ is regular, and there are distinct $A_\xi\subseteq\nu$ for $\xi<R^+$
such that
\begin{equation}\label{thin}
 |\{A_\xi\cap u:\xi<R^+\}|\le\nu\qquad(u\in[\nu]^{<\nu}).
\end{equation}
\end{lemma}
\begin{proof}
Since $\kappa$ is a strong limit and $2^\lambda>B$, we have
$\kappa\le\nu\le\lambda$. Also $2^{<\nu}\le R\le\nu^{+\alpha}$,
where the second inequality follows from minimality of $\lambda$ if
$\nu<\lambda$ and from $R\le B$ otherwise.

If $\nu$ is singular, set $\sigma=\cf\nu$. Taking restrictions along a
cofinal sequence in $\nu$ yields $2^\nu\le R^\sigma$. If $2^\sigma=R$,
then $R^\sigma=R$. If $2^\sigma<R$, the same equality follows from
Solovay's regular power theorem \cite{solovay}, in the formulation of
\cite[p.~46]{matet}. Here $R\ge\kappa$ is regular and $\sigma$ is infinite
regular. Both alternatives contradict the choice of $\nu$.
The appendix derives this contradiction using only Lemma~\ref{reg}
and a counting argument.

We next cover every subset of $R$ of size at most $\nu$ by a member of
a fixed family of at most $R$ sets of size at most $\nu$.
This is a special case of \cite[Proposition 7.3]{matet}, applied with the
dual ideal of a fine measure on $[R]^{<\kappa}$ and regular parameter $\nu^+$. We give the
short argument for this range. Write $R=\nu^{+\xi}$ with $\xi\le\alpha$.
Induct on $\gamma\le\xi$ to get such a family for $\nu^{+\gamma}$, keeping
$R$ as the bound on the number of sets. At zero use the whole domain.
At a successor each subset of size at most $\nu$ is bounded by regularity
of the successor cardinal. Pull the preceding family back along an
injection of each proper initial segment into the preceding cardinal,
then take the union of these families over all segments.

At a nonzero limit $\eta$, cover the intersections with the earlier
cardinals separately. Take all unions of fewer than $\kappa$ members of
the earlier families. These include the required covers since
$|\eta|<\kappa$. Each union has size at most $\nu$, and there are at
most $R$ possibilities by Lemma~\ref{reg} applied at $R$.

The binary nodes $(\gamma,s)$, with $\gamma<\nu$ and $s\subseteq\gamma$,
number at most $\nu\cdot 2^{<\nu}\le R$. Code them into $R$.
Each branch $A\subseteq\nu$ uses $\nu$ codes, one for each
$(\gamma,A\cap\gamma)$. Some covering set contains all the codes of more
than $R$ branches, since otherwise there would be at most $R$ branches.
Take $R^+$ of them. Every $u\in[\nu]^{<\nu}$ lies below some level by
regularity of $\nu$. At this level there are at most $\nu$ nodes among
the selected branches, proving \eqref{thin}.
\end{proof}

\topic{4}{Combining families at limit indices}
\parthead{Successor indices}
If $\alpha$ is a successor, use $R=B$ in Lemma~\ref{extract}. Its
family on the regular cardinal $\nu$ has size $B^+$. For a minimal fine
cover of $\nu$, Lemma~\ref{reg} gives regular $d(x)$ almost everywhere.
Also $d(x)\ge\rho$ almost everywhere. Hence $2^{d(x)}\le d(x)^{+\alpha}$
almost everywhere. Lemma~\ref{trace} bounds the family by
$\nu^{+\alpha}\le B$, a contradiction.

\parthead{Limit indices}
Suppose $\alpha$ is a nonzero limit. We first record two strict bounds.
For all sufficiently large cardinals $\mu<\kappa$ we have
\begin{equation}\label{internal}
 2^\mu\le 2^{\mu^+}\le(\mu^+)^{+\alpha}=\mu^{+\alpha},
 \qquad 2^\mu<\mu^{+\alpha}\quad\text{if }\mu\ge|\alpha|.
\end{equation}
Here $\mu^+<\kappa$ is regular, $1+\alpha=\alpha$, and
$\cf(\mu^{+\alpha})\le|\alpha|$, so K\"onig gives strictness.
Moreover,
\begin{equation}\label{external}
 2^\theta<B\qquad\text{for every cardinal }\theta<\lambda .
\end{equation}
Below $\kappa$ this follows by strong limitness. Otherwise minimality of
$\lambda$ gives $2^\theta\le\theta^{+\alpha}\le B$ and
$\cf B\le|\alpha|<\kappa\le\theta$ rules out equality.

For $i<\alpha$ put $R_i=\lambda^{+(i+1)}$. Take $\nu_i$ and
the first $R_i$ members
$(A^i_\xi)_{\xi<R_i}$ supplied by Lemma~\ref{extract}. Work on
$X=\alpha\times\lambda$, which has size $\lambda$. For $\xi<B$ let
$A_\xi\subseteq X$ have $i$-th section
\[
  (A_\xi)_i=
  \begin{cases}
  A^i_\xi & \xi<R_i,\\
  \varnothing & \xi\ge R_i .
  \end{cases}
\]
Any two distinct indices are distinguished on every sufficiently late
section. Thus $\A=\{A_\xi:\xi<B\}$ has size $B$.

\parthead{The common bound on the sections}
Take one minimal fine cover of $X$. Suppose $|T(x)|<d(x)$ almost
everywhere. For each $i<\alpha$ project every member of $T(x)$ to its
$i$-th section. For every pair of unequal sections put the ordered pair
$(i,a)$ into $S(x)$, where $a$ is their least difference. We have
\[
  |S(x)|\le |\alpha|\cdot |T(x)|^2<d(x)\qquad\text{almost everywhere}.
\]
Indeed, $|\alpha|^+<\kappa$, so $d(x)>|\alpha|$ almost everywhere.
The factor $|T(x)|^2$ bounds the number of pairs in every section
simultaneously, so the estimate holds even for singular $d(x)$. By \eqref{small},
$u=u(S)$ has size $\theta<\lambda$. By \eqref{external}, for all
sufficiently late $i$ we have $2^\theta\le R_i$, hence $\theta<\nu_i$.

\parthead{Finishing the limit case}
Fix such an $i$ and put $u_i=\{a<\nu_i:(i,a)\in u\}$.
For two distinct $\xi,\zeta<R_i$ with $A_\xi,A_\zeta\in H(T)$,
let $a$ be the first difference of $A^i_\xi$ and $A^i_\zeta$.
Almost everywhere $(i,a)\in D(x)$ and both restrictions pass the test.
Thus $(i,a)\in S(x)$ almost everywhere, so $a\in u_i$.
Since $|u_i|\le\theta<\nu_i$, equation~\eqref{thin} gives
\[
  |\{\xi<R_i: A_\xi\in H(T)\}|\le\nu_i\le\lambda.
\]
The sets of indices on the left, as $i$ ranges over any nonempty final segment of
$\alpha$, cover all indices captured by $T$. This is the reason for using
the same index in all the sections. A union of at most $\lambda$ such
sets gives $|H(T)|\le\lambda$.

By \eqref{internal}, $2^{d(x)}<d(x)^{+\alpha}$ almost everywhere.
Continuity and $\kappa$-completeness give a single $\beta<\alpha$ such
that $2^{d(x)}\le d(x)^{+\beta}$ almost everywhere. Lemma~\ref{count}
now gives
\[
 B=|\A|\le\lambda^{+\beta}<\lambda^{+\alpha}=B.
\]
This contradiction completes the proof of Theorem~\ref{main}.\hfill$\square$

\topic{5}{Separating the limit hypothesis}
\noindent
At a limit index the choice of a smaller bound can depend on the cardinal.
The following example shows that even discarding a bounded initial
segment of the regular cardinals need not give a uniform choice.
\begin{theorem}[Relative consistency]\label{separation}
Assume GCH and a supercompact cardinal. There is a forcing extension
with a strongly compact cardinal $\kappa$ such that
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item $2^\nu<\nu^{+\omega^2}$ for every infinite cardinal $\nu$.
\item For every $\beta<\omega^2$, regular cardinals $\nu$ with
$2^\nu>\nu^{+\beta}$ are unbounded in $\kappa$ and occur arbitrarily high
above $\kappa$.
\end{enumerate}
If the ground model has GCH and a supercompact limit of supercompact
cardinals, one can also require that $\kappa$ is not supercompact.
\end{theorem}

\parthead{Forcing theorem}
We use Menas \cite{menas} in the form of Honz\'ik
\cite[(2.4), Definition 2.19 and Theorem 2.20]{honzik}. Under GCH a locally
definable Easton function $F$ on the infinite regular cardinals can be
realized by reverse Easton forcing preserving cardinals, cofinalities and
all ground-model supercompact cardinals, provided that
$F(\nu)<\theta$ whenever $\nu<\theta$ and $\theta$ is supercompact.
Realization means $2^\nu=F(\nu)$ at every infinite regular $\nu$.
For the last assertion we use the argument of Menas
\cite{menasSC} as in Apter, Dimopoulos and Usuba \cite[Introduction]{adu}.

\parthead{The prescribed values}
By ordinal division each index has a unique expression
$\xi=\omega^2\cdot q+\omega\cdot m+n$ with $q$ an ordinal and $m,n<\omega$.
For infinite regular $\nu=\aleph_\xi$ prescribe
\begin{equation}\label{equation}
 F(\nu)=\aleph_{\omega^2\cdot q+\omega\cdot(2m+1)+1}
       =\nu^{+(\omega\cdot(m+1)+1)} .
\end{equation}
For example, $F(\aleph_1)=\aleph_{\omega+1}$ and
$F(\aleph_{\omega+1})=\aleph_{\omega\cdot3+1}$.
In general, adding $\omega\cdot(m+1)$ to $\xi$ absorbs $n$.
For fixed $q$, the value is constant in $n$ and increases with $m$.
The output index stays below $\omega^2\cdot(q+1)$, so $F$ is
nondecreasing. Each value is a successor cardinal strictly above $\nu$,
giving $\cf F(\nu)>\nu$. Every inaccessible $\theta$ is closed under $F$
since $\nu^{+\omega^2}<\theta$ whenever $\nu<\theta$, by regularity
and the limit-cardinal property of $\theta$.

\topic{6}{Realization and the two witnesses}
\parthead{Local definition}
Let $\varphi(x,y)$ express that $x$ is infinite regular and $y$ is
its prescribed value in \eqref{equation}. Let $\psi$ assert that
$\omega$ exists and that every infinite regular cardinal has an output.
Then $V\models\psi$. Suppose $H(\gamma)\models\psi$ for a cardinal
$\gamma$, so $\gamma>\omega$. This transitive set computes cardinality and
regularity correctly for ordinals below $\gamma$. Bijections and cofinal
maps between two such ordinals have hereditary size below $\gamma$.
The enumerations of the infinite cardinals up to a given cardinal
below $\gamma$ and the graphs witnessing the ordinal arithmetic on
its index also have hereditary size below $\gamma$.
Thus $\varphi$ agrees with the actual graph on pairs below $\gamma$.
Totality inside $H(\gamma)$ gives $F(\nu)<\gamma$ for every regular
$\nu<\gamma$ in the domain. This is the local definability required
by Menas's theorem.

\parthead{In the extension}
Apply Menas's theorem to $F$. Cardinals and cofinalities are preserved,
so the same ordinal formula describes $F$ in the extension.
Equation~\eqref{equation} gives the strict bound on regulars, and at
singular $\nu$ we have
\[
 2^\nu\le 2^{\nu^+}<(\nu^+)^{+\omega^2}=\nu^{+\omega^2}.
\]
The gaps $\omega+1,\ \omega\cdot2+1,\ \omega\cdot3+1,\ldots$ are cofinal
in $\omega^2$. Fix $\beta<\omega^2$ and choose $m<\omega$ with $\beta<\omega\cdot(m+1)+1$.
Taking $n=1$ gives successor cardinals
$\nu_q=\aleph_{\omega^2\cdot q+\omega\cdot m+1}$ at which the $\beta$
bound fails. For inaccessible $\kappa$ the indices with $q<\kappa$
are below $\kappa$ and cofinal in it, since each is countable or
has cardinality $|q|$ and exceeds $q$. Hence the $\nu_q$ are cofinal
in $\aleph_\kappa=\kappa$. Arbitrarily large $q$ give arbitrarily large
examples above $\kappa$. In particular a preserved supercompact
cardinal witnesses both assertions.

\parthead{A witness without supercompactness}
Under the stronger assumption the extension still has a supercompact
limit of supercompacts. Let $\kappa$ be the least measurable limit of
supercompacts. For every $i<\kappa$ choose a supercompact $\eta_i$ strictly
between $i$ and $\kappa$. Fix a nonprincipal $\kappa$-complete measure $W$ on $\kappa$.
Given $|X|\ge\kappa$, choose fine $\eta_i$-complete ultrafilters $U_i$
on $[X]^{<\eta_i}$. Define an ultrafilter $U$ on $[X]^{<\kappa}$ by
\[
 A\in U \quad\Longleftrightarrow\quad
 \{i<\kappa:A\cap [X]^{<\eta_i}\in U_i\}\in W .
\]
Fineness follows from that of each $U_i$. For $\tau<\kappa$ members
of $U$, intersect the corresponding $\tau$ members of $W$ and
restrict to $i>\tau$. This tail is in $W$ and $\eta_i>\tau$ there,
so $\eta_i$-completeness puts the intersection in $U_i$ after restriction
for $W$-almost every $i$. Hence the intersection belongs to $U$. Thus $\kappa$ is strongly compact.

If $\kappa$ were supercompact, take a supercompactness embedding
$j:V\to M$ in this extension with critical point $\kappa$,
$j(\kappa)>2^\kappa$ and $M$ closed under $2^\kappa$-sequences.
Closure gives $\PP(\kappa)\subseteq M$ and $W\in M$ by enumeration,
so $M$ sees $\kappa$ as measurable.
Each supercompact below $\kappa$ is fixed by $j$ and remains supercompact
in $M$ by elementarity. Thus $M$ sees a measurable limit of supercompacts below $j(\kappa)$,
contradicting elementarity of the choice of $\kappa$. The separation follows at $\kappa$.\hfill$\square$

\parthead{A finite comparison}
Starting from GCH and a supercompact $\kappa$, prescribe instead
$F(\nu)=\nu^{++}$ on the infinite regulars. This increasing function
takes regular values above its inputs and respects every inaccessible.
The same local definition works using two cardinal successors.
Menas's theorem gives an extension in which GCH fails at every infinite
regular cardinal. Yet the hypothesis of Theorem~\ref{main} holds at
$\alpha=2$, so $2^\lambda\le\lambda^{++}$ for all $\lambda\ge\kappa$,
including singular $\lambda$.

\topic{7}{Formal verification and provenance}
\parthead{Propagation}
Lean 4.36.0 verifies Theorem~\ref{main} as
\codefile{Propagation/Main.lean}{\texttt{ordinal\_propagation}} in the namespace \texttt{Propagation}.
The declaration \codefile{Propagation/Statement.lean}{\texttt{continuous\_propagation}} expands the fine ultrafilter
hypothesis and allows any iteration satisfying the three recursion
equations on page~1. The development proves existence and uniqueness
of this iteration. It also checks the second-successor case and
Corollary~\ref{omega} separately. The appendix gives the proof used in
Lean for the singular case of Lemma~\ref{extract}. All cardinal variables
and the domains of the ultrafilters lie in a common arbitrary universe.

\parthead{Separation}
For Theorem~\ref{separation}, Lean checks the Easton conditions,
closure below inaccessible cardinals and the local definition in
the language of membership and equality. Menas's theorem supplies
the forcing extension and preservation of supercompactness. This
step is external to the formalization.

In the extension the explicit premise \codefile{Propagation/Application.lean}{\texttt{RegularEquation}} says
that $2^\nu=F(\nu)$ on the infinite regular cardinals, with $F$ given by
\eqref{equation}. Under this premise \texttt{omega\_square\_separation}
proves both assertions at every strongly compact cardinal.
The declaration \texttt{omega\_square\_nonsupercompact} gives the final
claim under the same equation and the existence of a supercompact
limit of supercompacts. The axiom reports for both parts of the paper
list only propositional extensionality, classical choice and quotient
soundness.

\parthead{Proof files}
The \href{\proofurl/tree/\proofrev}{Lean source},
\codefile{PROOF_GUIDE.md}{proof guide} and
\codefile{VERIFICATION.md}{verification record} are available at
revision \texttt{74683fc0d} of
\href{\proofurl}{\texttt{strong-compactness-continuum}}.
Both \texttt{leanchecker} and \texttt{leanchecker-paranoid} accepted an
export of 29 theorems with their dependencies. The full environment was
also replayed from scratch, including imports. Lean4Lean checked nine
selected declarations and their dependencies, among them the expanded
statement of Theorem~\ref{main} and both applications of the equation
on regular cardinals.

\parthead{Research direction and use of AI}
Serafim Batzoglou directed the investigation, selected the questions
and requested the formalization. GPT 6.3 Astra, running in OpenAI Codex,
developed the mathematical arguments, wrote the Lean proofs and drafted
the manuscript. In particular, it developed the counting argument at
limit indices and the application of Menas's theorem.

\parthead{Human review}
Batzoglou has checked and understood the statement of
the main theorem and its significance. He has not independently verified
the proof.

\topic{A}{Regularity of the first exponent}
\noindent
We give the alternative argument used in Lean for the singular case
of Lemma~\ref{extract}. It uses a form of Silver's counting argument
\cite[Section 8, Theorems 8.12--8.13]{jech}. We retain $\nu,R,\lambda$
from that lemma and suppose that $\nu$ is singular.

\parthead{Small unions}
If $D$ is the union of fewer than $\kappa$ sets $D_i$, each with
$2^{|D_i|}\le Q$ for a regular $Q\ge\kappa$, then $2^{|D|}\le Q$.
Code each restriction by a point of $Q$ and take the graph of the
resulting function. Its size is below $\kappa$ and its ambient set has
size at most $Q$. Apply Lemma~\ref{reg}. With $Q=R$ and $D=\nu$, this
implies $\sigma=\cf\nu\ge\kappa$, by minimality of $\nu$.

Now $\nu$ is a strong limit. For $\kappa\le\theta<\nu$ we have
$2^\theta\le\theta^{+\alpha}<\nu$ by minimality of $\lambda$, since
$\nu$ is a limit cardinal and $|\alpha|<\cf\nu$. Below $\kappa$ use
strong limitness of $\kappa$. We show $2^\nu\le\nu^+$, contradicting
$\nu^+\le R<2^\nu$.

\parthead{Countable unions}
Cover $\nu$ by $\sigma$ sets $W_i$ of size below $\nu$, each a union
of sets $P_{i,n}$ for $n<\omega$ with
$|P_{i,n+1}|=\max(\kappa,2^{|P_{i,n}|})$. Start with a cofinal sequence of
initial segments as $P_{i,0}$. The recursion works by strong limitness,
and $\sigma>\omega$ keeps each union small.
Let $J=[\sigma]^{\le\aleph_0}$ and $D_w=\bigcup_{i\in w}W_i$.
For nonempty $w$, every constituent $P_{i,n}$ has at most $|D_w|$
subsets, so the small union argument gives $2^{|D_w|}\le |D_w|^+$.
This bound also holds for the empty union.

\parthead{Ordering the subsets}
Take an ultrafilter $V$ on $J$ containing, for each function
$g:\sigma\to\sigma$, the set of nonempty $w$ closed under $g$.
The finite intersection property follows by closing a singleton under
finitely many functions. Constants give fineness. Inject the power set of
each $D_w$ into $|D_w|^+$. Order subsets $A$ of $\nu$ by the codes of
$A\cap D_w$ modulo $V$. This order is linear by fineness. We use no
completeness of $V$.

Fix $B_0\subseteq\nu$. At each $w$ label the codes strictly below the code
of $B_0\cap D_w$ injectively by elements of $D_w$. For each predecessor
$A$, there is an $i<\sigma$ such that for every $j<\sigma$ some $w$
containing $j$ gives $A$ a label in $W_i$. Otherwise choose a counterexample
$j=g(i)$ for each $i$ and take $w$ closed under $g$ where $A$ has a label.
That label is in some $W_i$ with $i\in w$, contradicting $g(i)\in w$.

For fixed $i$, the pairs $(w,y)$ with label $y\in W_i$ determine $A$,
since they recover the restriction to each $W_j$. There are at most
$2^{|J|\cdot |W_i|}<\nu$ such records, as $|J|\le 2^\sigma<\nu$.
Thus each element has at most $\nu$ predecessors. Any $\nu^+$ elements,
if available, must be cofinal. Their closed initial segments cover the
order, proving $2^\nu\le\nu^+$.\hfill$\square$

\Needspace{5\baselineskip}
\pdfbookmark[1]{References}{refs}
\end{document}